\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[textwidth=6.5in,top=0.92in,bottom=0.96in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Exact online token coloring of the bull graph},
  pdfauthor={Yingtao Chen},
  pdfsubject={Online graph coloring and winning partial colorings},
  pdfkeywords={online coloring, token graph, bull graph, incremental multicoloring, edge coloring}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{example}{Example}

\title{\vspace{-1.5em}Exact online token coloring of the bull graph}
\author{Yingtao Chen\\\small\href{mailto:aqu.chen@gmail.com}{\texttt{aqu.chen@gmail.com}}}
\date{December 28, 2026 \quad$\cdot$\quad Revised January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
In the online token coloring game on the bull graph $B$, an adversary places tokens sequentially on vertices of $B$ (with repetitions allowed), promising that the resulting token conflict graph remains $w$-colorable for a known positive integer $w$, while the algorithm colors each token immediately and irrevocably.
We prove that the optimal worst-case palette size is $f(w,B) = w + \lfloor(w+4)/6\rfloor$ for every $w \ge 1$.
The resulting limiting ratio $7/6$ settles the asymptotic problem for the bull graph posed by Milans and Wigal.
Moreover, for any palette of size $w + s$ with $s \ge 1$ and $w \le 6s+1$---a range covering every optimal palette for $w \ge 2$---we characterize all winning partial colorings by four inequalities involving three residual resource quotas and three color-overlap counts, yielding an $O(1)$-time online coloring rule.
Finally, we establish an exact offline completion criterion and exhibit two partial colorings from which every legal future demand can be completed when known in advance, yet only one admits a single online strategy covering all continuations.
\end{abstract}

\noindent\textbf{Keywords:} online coloring, bull graph, token graph, incremental multicoloring, edge coloring.\\
\noindent\textbf{MSC 2020:} 05C15, 68W27.

\section{The game and its three resources}

In the token coloring game of Milans and Wigal~\cite[p.~154]{MW20}, a host graph $G$ and a positive integer width $w$ are fixed and known to both players.
At each step, the adversary places a token on a vertex of $G$, possibly placing multiple tokens on the same vertex.
Two tokens conflict if they occupy equal or adjacent vertices of $G$.
The algorithm must immediately and irrevocably assign each new token a color distinct from those of all conflicting tokens.
The adversary promises that after every step the conflict graph of played tokens admits a proper $w$-coloring.
Let $f(w,G)$ denote the minimum palette size sufficient against all legal adversary strategies of width at most $w$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[
  vtx/.style={circle, fill=black!85, text=white, font=\small\sffamily\bfseries, minimum size=20pt, inner sep=1pt},
  edge/.style={line width=0.9pt, draw=black!75}
]
  \node[vtx] (x)  at (-3.6, 0.0) {$x$};
  \node[vtx] (A)  at (-1.3, 0.0) {$A$};
  \node[vtx] (y)  at ( 0.0,-1.0) {$y$};
  \node[vtx] (Bp) at ( 1.3, 0.0) {$B'$};
  \node[vtx] (z)  at ( 3.6, 0.0) {$z$};
  \draw[edge] (x) -- (A) -- (Bp) -- (z);
  \draw[edge] (A) -- (y) -- (Bp);
\end{tikzpicture}
\caption{The bull graph $B$ on vertices $\{x, A, y, B', z\}$; tokens at $A$ and $B'$ use two resources.}
\label{fig:bull}
\end{figure}

Label the five vertices of the bull graph $B$ as $x, A, y, B', z$ (Figure~\ref{fig:bull}), writing $B'$ for the right degree-$3$ vertex to avoid confusion with the host graph $B$.
Associate three resources $L, C, R$ with the vertices so that the five token types $x, y, z, A, B'$ use the resource sets $\{L\}, \{C\}, \{R\}, \{L,C\}$, and $\{C,R\}$, respectively.
We call $x, y, z$ \emph{singleton} tokens and $A, B'$ \emph{joint} tokens.
Two tokens conflict if and only if their resource sets intersect.
Define the \emph{load} of a resource as the number of tokens currently using it.
Since all tokens using a given resource form a clique in the token graph, every legal play keeps all three loads at most $w$.
Conversely, whenever each resource has load at most $w$, one can first assign all $A$ and $B'$ tokens pairwise distinct colors (since all of them use $C$), and then color the singleton tokens independently at each resource using colors still unused there.
Thus the width-$w$ promise is equivalent to bounding each of the three resource loads by $w$.

\begin{theorem}\label{thm:exact}
For every positive integer $w$, with $k = \lfloor w/2 \rfloor$,
\[
  f(w,B) = w + \left\lceil \frac{k}{3} \right\rceil
         = w + \left\lfloor \frac{w+4}{6} \right\rfloor.
\]
\end{theorem}

Milans and Wigal~\cite[Corollary~9, pp.~162--163]{MW20} proved
$\frac{7}{3}\lfloor w/2 \rfloor \le f(w,B) \le 3\lceil w/2 \rceil$
and left the asymptotic behavior of $f(w,B)$ open~\cite[Section~4, p.~164]{MW20}.
For even $w$, rounding their lower bound up to an integer already matches Theorem~\ref{thm:exact}, whereas for odd $w$, Theorem~\ref{thm:exact} raises that rounded bound by $1$.
The central tension in coloring $B$ online is how many free colors to keep shared between the two ends $L$ and $R$: greater overlap preserves flexibility before the adversary commits to one side, whereas smaller overlap leaves more distinct colors available when joint requests arrive on both sides.
Balancing these two pressures yields both the lower bound in Section~\ref{sec:lower} and the matching strategy and winning-state characterization in Sections~\ref{sec:state}--\ref{sec:strategy}.

\section{Why spare colors are necessary}\label{sec:lower}

Repeating $w$ tokens at $x$ already forces at least $w$ colors, so any winning palette has size $w + s$ for some nonnegative integer $s$.
We adapt the adversary construction of Milans and Wigal~\cite[Proposition~6 and Corollary~9, pp.~162--163]{MW20}, matching their vertices $(u_1,u_2,u_3)$ to our $(x,y,z)$.
Fix a winning strategy using $w + s$ colors and set $k = \lfloor w/2 \rfloor$.
First present $w - k$ tokens at $x$ and $w - k$ tokens at $z$.
(For odd $w = 2k+1$, whereas the proof in~\cite{MW20} reduces the width to $2k$, we place $w - k = k+1$ tokens at each end and keep each joint phase below at $k$ tokens.)
After this prefix, let $X_0$ and $Z_0$ denote the sets of colors still free at $L$ and $R$, respectively; each has size $k + s$.
Let $t_0 = |X_0 \cap Z_0|$ be the number of colors free at both ends.
Both continuations below start from the same coloring of this prefix.

\paragraph{Both sides.}
Present $k$ tokens at $A$ and $k$ tokens at $B'$.
The end loads reach $w$ and the center load is $2k \le w$, so this continuation is legal.
Because all $2k$ joint tokens conflict at $C$, they require $2k$ distinct colors from $X_0 \cup Z_0$.
Hence $2(k+s) - t_0 = |X_0 \cup Z_0| \ge 2k$, which gives $t_0 \le 2s$.

\paragraph{Either side.}
Alternatively, present $w - k$ tokens at $y$, leaving a set $Y_1$ of $k + s$ free colors at $C$.
From this position, the adversary may next present either $k$ tokens at $A$ or $k$ tokens at $B'$, reaching load $w$ at the center and at the chosen end.
To survive both branches, $Y_1$ must contain at least $k$ colors from $X_0$ and at least $k$ colors from $Z_0$.
Consequently,
\[
  t_0 = |X_0 \cap Z_0| \ge |Y_1 \cap X_0 \cap Z_0| \ge k + k - (k+s) = k - s.
\]

Combining $k - s \le t_0 \le 2s$ yields $3s \ge k$, and therefore $s \ge \lceil k/3 \rceil$.
This proves the lower bound $f(w,B) \ge w + \lceil \lfloor w/2 \rfloor / 3 \rceil$ of Theorem~\ref{thm:exact}.

\section{Winning partial colorings and offline completions}\label{sec:state}

Fix a positive integer $w$, a nonnegative integer $s$, and a proper partial coloring from a palette of $w + s$ colors whose three resource loads are at most $w$.
Let $a, b, c$ be the remaining quotas at $L, R, C$, respectively, each equal to $w$ minus the current load.
The sets $X, Z, Y$ of colors free at $L, R, C$ then have sizes $a + s$, $b + s$, and $c + s$.
The sets $I = X \cap Y$ and $J = Z \cap Y$ consist of the colors currently available for $A$-tokens and $B'$-tokens, respectively.
Write
\[
  i = |I|, \qquad j = |J|, \qquad u = |I \cup J|, \qquad t = |I \cap J|.
\]
Thus $t$ counts the colors free at all three resources.
Since $u = i + j - t$, the three quotas $a, b, c$ together with $i, j, t$ determine all four counts.

A partial coloring is \emph{winning} if a single online strategy can extend it through every continuation respecting the three load bounds; legality of future requests depends solely on the loads, not on prior color assignments.
Define the thresholds
\begin{align*}
  h &= \min(a+b, c), & m &= \min(a, b, c),\\
  d &= \min\bigl(2a, 2b, \max(a,b), c\bigr),\\
  p &= \max\bigl(\min(a,c),\, \min(2a,h) - 2s\bigr),\\
  q &= \max\bigl(\min(b,c),\, \min(2b,h) - 2s\bigr),\\
  g &= \max(0,\, m - s,\, d - 3s).
\end{align*}

\begin{theorem}\label{thm:win}
For integers $s \ge 1$ and $1 \le w \le 6s + 1$, a proper partial coloring from $w + s$ colors with all three loads at most $w$ is winning if and only if
\begin{equation}\label{eq:win}
  i \ge p, \qquad j \ge q, \qquad u \ge h, \qquad t \ge g.
\end{equation}
\end{theorem}

As we show in Section~\ref{sec:necessary}, the inequalities~\eqref{eq:win} are necessary for every positive integer $w$ and every integer $s \ge 0$.
For $s \ge 1$, Theorem~\ref{thm:exact} gives a direct interpretation of the width range:
\[
  w \le 6s + 1
  \quad\Longleftrightarrow\quad
  \lfloor w/2 \rfloor \le 3s
  \quad\Longleftrightarrow\quad
  f(w,B) \le w + s.
\]
Thus Theorem~\ref{thm:win} characterizes every legal partial coloring on an optimal palette for every $w \ge 2$, even when earlier moves departed from our strategy.

\subsection*{Comparison with offline completions}

Consider a fixed proper partial coloring.
A \emph{future demand vector} specifies how many additional tokens of each of the five types will arrive; it is \emph{legal} if its additional loads do not exceed the remaining quotas $a, b, c$.
With advance knowledge of the demand vector, one may choose a different completion for each vector, whereas an online strategy must make identical choices along any shared prefix of two continuations.

\begin{proposition}[Offline completion criterion]\label{prop:offline}
For any positive integer $w$ and any integer $s \ge 0$, every legal future demand vector admits a completion from the current position if and only if
\begin{equation}\label{eq:offline}
  i \ge \min(a,c), \qquad j \ge \min(b,c), \qquad u \ge h.
\end{equation}
\end{proposition}

\begin{proof}
Presenting $\min(a,c)$ tokens at $A$ alone, or $\min(b,c)$ tokens at $B'$ alone, yields the first two inequalities.
Presenting $\min(a,h)$ tokens at $A$ together with $h - \min(a,h) \le b$ tokens at $B'$ is legal and requires $h$ distinct colors from $I \cup J$, yielding $u \ge h$.

Conversely, fix any legal future demand vector with $\ell$ copies of $A$ and $r$ copies of $B'$.
By~\eqref{eq:offline}, we have $\ell \le i$, $r \le j$, and $\ell + r \le u$.
Select $\ell$ colors from $I$, choosing colors in $I \setminus J$ first.
This leaves $\min(j, u - \ell) \ge r$ unused colors in $J$ for the $B'$-tokens.
After coloring all joint tokens, the left, right, and center resources retain $a + s - \ell$, $b + s - r$, and $c + s - \ell - r$ free colors, respectively, so each resource can color its remaining singleton demand independently.
This completion applies to any arrival order realizing the demand vector.
\end{proof}

\begin{example}[Same offline completions, opposite online outcomes]
Take $w = 7$ and $s = 1$ with palette $\{1,\ldots,8\}$, fix $X = \{1,2,3,4\}$ and $Y = \{1,\ldots,7\}$, and compare two choices of $Z$.
Both positions are reachable using singleton tokens alone (assigning $\{1,\ldots,8\}\setminus X$ to $x$-tokens, and similarly at $y$ and $z$), and both have $(a,b,c) = (3,3,6)$ and $(p,q,h,g) = (4,4,6,2)$.

\begin{center}
\begin{tabular}{@{}lcccc@{\qquad}cc@{}}
\toprule
Right free set $Z$ & $i$ & $j$ & $u$ & $t$ & Offline completions & Online outcome\\
\midrule
$\{4,5,6,7\}$ & 4 & 4 & 7 & 1 & $500/500$ & Losing\\
$\{3,4,5,6\}$ & 4 & 4 & 6 & 2 & $500/500$ & Winning\\
\bottomrule
\end{tabular}
\end{center}

Both positions satisfy~\eqref{eq:offline}.
For each pair $(\ell, r) \in \{0,1,2,3\}^2$, the singleton demands range independently from $0$ to $3-\ell$, $3-r$, and $6-\ell-r$, so the total number of legal demand vectors (including the zero vector) is
\[
  \sum_{\ell=0}^{3}\sum_{r=0}^{3}(4-\ell)(4-r)(7-\ell-r) = 500,
\]
and every one of these $500$ vectors can be completed offline from either position.

In the first position, let three center singletons $y$ arrive.
If three $A$-tokens will follow, an offline planner uses colors $5,6,7$ on the $y$-tokens; if three $B'$-tokens will follow, it uses $1,2,3$ instead.
An online strategy, however, must color all three $y$-tokens before learning which side will be requested.
The four center colors left free must therefore include at least three colors from $X$ and at least three from $Z$, which requires at least two colors in $X \cap Z$, yet only color $4$ is shared.
Accordingly, $t \ge 2$ is the sole inequality of~\eqref{eq:win} violated by the first position.

In the second position, leaving $\{2,3,4,5\}$ free at $C$ handles both branches, and Theorem~\ref{thm:win} guarantees a single online strategy for \emph{all} legal continuations because all four inequalities hold.
Even though the losing position has the strictly larger union $I \cup J$, the five counts $(a,b,c,i,j)$ alone cannot decide online winnability: gaining union size at the expense of the triple intersection $t$ can turn a winning position into a losing one.
\end{example}

\section{Necessity from legal continuations}\label{sec:necessary}

Let $w \ge 1$ and $s \ge 0$ be arbitrary, and fix a winning online strategy from the current position.
Throughout this section, every legal prefix of requests is answered according to this fixed strategy, so its restriction to the resulting history remains a winning strategy from the reached position.

\paragraph{Basic bounds.}
Every winning position admits a completion for each legal future demand vector, so~\eqref{eq:offline} holds by Proposition~\ref{prop:offline}.
To lower-bound $t$, reduce the center quota to $m$ by presenting $c - m$ center singletons $y$.
In the resulting position, the $m + s$ free center colors must contain at least $m$ colors free at $L$ and at least $m$ colors free at $R$, forcing at least $m - s$ colors to remain free at all three resources.
Since free color sets can only shrink, $t \ge m - s$ holds in the original position.

\paragraph{The stronger bound on $i$.}
If $a \ge c$, then $i \ge c \ge \min(2a,h) - 2s$ already holds.
Otherwise $a < c$; set $b' = \min(a, b, c-a)$ and present $b - b'$ right singletons $z$.
Denoting counts after this prefix by primes, we have $i' = i$ because $z$-tokens affect neither $X$ nor $Y$.
Since $b' \le a < c$, the updated quotas satisfy $m' = \min(a, b', c) = b'$ and $h' = \min(a+b', c) = a + b'$.
The basic bounds therefore give $u' \ge a + b'$ and $t' \ge b' - s$, while $j' \le |Z'| = b' + s$.
Hence
\[
  i = i' = u' - j' + t'
    \ge (a+b') - (b'+s) + (b'-s)
    = a + b' - 2s = \min(2a,h) - 2s.
\]
Thus $i \ge p$, and left--right symmetry gives $j \ge q$.

\paragraph{The stronger bound on $t$.}
Assume $a \le b$ by symmetry, set $c' = \min(b,c)$, and present $c - c'$ center singletons $y$.
Since $a \le b$, we have $\max(a,b) = b$ and $d = \min(2a, b, c) = \min(2a, c')$, while in the resulting position $h' = \min(a+b, c') = c'$.
The bounds already proved yield $j' \ge \min(b,c') = c'$ and $i' \ge \min(2a, c') - 2s$.
Because both $I'$ and $J'$ are subsets of the free center set $Y'$ of size $c' + s$, we obtain
\[
  t \ge t' = |I' \cap J'| \ge i' + j' - |Y'|
    \ge \min(2a, c') - 2s + c' - (c'+s) = d - 3s.
\]
Combining this with $t \ge 0$ and $t \ge m - s$ yields $t \ge g$, completing necessity.

\section{A capacity lemma}

Our online strategy relies on three arithmetic inequalities relating the thresholds at the current or updated quotas.

\begin{lemma}\label{lem:cap}
Let $a, b, c, w, s$ be integers with $s \ge 1$, $w \ge 1$, and $0 \le a, b, c \le w \le 6s + 1$.
Set $\alpha = \min(a,c)$ and $\beta = \min(b,c)$.
Then the following inequalities hold, together with their left--right reflections obtained by exchanging $a$ with $b$, $\alpha$ with $\beta$, and $p$ with $q$:
\begin{align}
  g \le p &\le \min(\alpha + s,\, h), \qquad \text{with } g < p \text{ if } \alpha > 0, \label{eq:cap1} \\
  h + g &\le \alpha + s + q, \label{eq:cap2} \\
  p + q &\le h + s + g. \label{eq:cap3}
\end{align}
\end{lemma}

\begin{proof}
By symmetry, assume $a \le b$.
Then $\alpha \le \beta$, $m = \alpha$, and $d = \min(2\alpha, \beta)$.
Since $\beta \le h \le \alpha + \beta$, the quantity $\delta = \alpha + \beta - h$ satisfies $0 \le \delta \le \alpha$.
For each integer $v$ with $0 \le v \le h$, define $E(v) = \max\bigl(0,\, \min(v, h-v) - 2s\bigr)$.
Using $\min(2a, h) = \min(2\alpha, h)$ and its reflection, together with $h - \beta = \alpha - \delta \le \beta$, we obtain
\[
  p = \alpha + E(\alpha), \qquad q = \beta + E(\beta), \qquad E(\beta) = \max(0,\, \alpha - \delta - 2s).
\]

For every integer $v \in [0, h]$, the width hypothesis $h \le c \le 6s + 1$ implies $\min(v, h-v) \le \lfloor h/2 \rfloor \le 3s$, so $E(v) \le s$ and $E(v) \le h - v$; this gives the upper bounds in~\eqref{eq:cap1}.
Because $h \ge \beta \ge d$, we also have $p \ge d - 2s$ and $p \ge \alpha$.
Whenever $\alpha > 0$, these two bounds make $p$ strictly exceed all three terms defining $g$; when $\alpha = 0$, we have $p = g = 0$.
The reflected lower bound follows from $q \ge \beta \ge d$ and $s \ge 1$, with $q > g$ whenever $\beta > 0$.

Since $\alpha - \delta \le \min(\alpha, \beta - \delta) = \min(\alpha, h - \alpha)$, we have $E(\beta) \le E(\alpha)$.
In~\eqref{eq:cap2} and its reflection, the smaller of the two right-hand sides minus $h$ is therefore
\[
  s + \delta + E(\beta) = \max(s + \delta,\, \alpha - s),
\]
which dominates $0$ and $\alpha - s$.
If $d - 3s > \alpha - s$, then $2\alpha \ge d > \alpha + 2s$ forces $\alpha \ge 2s + 1$ by integrality, whence
\[
  d \le \beta = h - \alpha + \delta \le (6s + 1) - (2s + 1) + \delta = 4s + \delta,
\]
so $d - 3s \le s + \delta$.
This proves~\eqref{eq:cap2} and its reflection.

For~\eqref{eq:cap3}, write $p + q - h = \delta + E(\alpha) + E(\beta)$.
If $E(\beta) > 0$, then this sum equals $\alpha - 2s + E(\alpha) \le \alpha - s \le g$.
If $E(\alpha) = E(\beta) = 0$, it equals $\delta \le \alpha \le g + s$.
In the remaining case $E(\beta) = 0 < E(\alpha)$, we have
\[
  \delta + E(\alpha) = \min(\alpha + \delta,\, \beta) - 2s \le d - 2s \le g + s,
\]
since $\alpha + \delta \le 2\alpha$ implies $\min(\alpha + \delta, \beta) \le d$.
\end{proof}

\section{How a move changes the counts}

By their definitions, all four thresholds $p, q, h, g$ are nondecreasing in each quota $a, b, c$.
From this point onward, primes denote values evaluated after a single legal request; in particular, $p' \le p$, $q' \le q$, $h' \le h$, and $g' \le g$.

The free center colors $Y$ partition into four disjoint categories: colors outside $I \cup J$, colors in $I \setminus J$ (\emph{left-exclusive}), colors in $J \setminus I$ (\emph{right-exclusive}), and colors in $I \cap J$ (\emph{shared}), of sizes $c + s - u$, $i - t$, $j - t$, and $t$, respectively.
At the left and right ends, $a + s - i$ free colors lie outside $I$ and $b + s - j$ lie outside $J$.
Thus the quotas and counts determine which categories are nonempty, and for a given request, all choices within a single category induce the same update to $(i, j, u, t)$ (Table~\ref{tab:updates}).
Note in particular that using a shared color at $x$ removes it from $I$ while leaving it in $J$, whereas using a shared color at $y$, $A$, or $B'$ removes it from both $I$ and $J$.

\begin{table}[htb]
\centering
\begin{tabular}{@{}lc@{}}
\toprule
Request and color category & $(\Delta i,\Delta j,\Delta u,\Delta t)$\\
\midrule
$x$ outside $I$, $z$ outside $J$, or $y$ outside $I \cup J$ & $(0,0,0,0)$\\
$x$, $y$, or $A$ using $I \setminus J$ & $(-1,0,-1,0)$\\
$z$, $y$, or $B'$ using $J \setminus I$ & $(0,-1,-1,0)$\\
$x$ using $I \cap J$ & $(-1,0,0,-1)$\\
$z$ using $I \cap J$ & $(0,-1,0,-1)$\\
$y$, $A$, or $B'$ using $I \cap J$ & $(-1,-1,-1,-1)$\\
\bottomrule
\end{tabular}
\caption{Changes in $(i,j,u,t)$ for every legal combination of request and color category.}
\label{tab:updates}
\end{table}

\section{A strategy preserving the four inequalities}\label{sec:strategy}

Assume $s \ge 1$ and $1 \le w \le 6s + 1$.
We show that for every legal request from a position satisfying~\eqref{eq:win}, there is a color choice whose successor again satisfies~\eqref{eq:win}.
Because the updated quotas still satisfy the hypotheses of Lemma~\ref{lem:cap}, any count left unchanged automatically meets its new threshold.

\paragraph{Left singleton $x$ ($a \ge 1$).}
Use a free left color outside $I$ if one exists; all four counts remain unchanged.
Such a color always exists when $c = 0$, since $i \le |Y| = s < a + s$.
Otherwise $c > 0$ and $i = a + s$, so $i - 1 = a - 1 + s \ge p'$ by~\eqref{eq:cap1}.
Since $t \ge g \ge g'$, if $t > g'$ we choose a shared color, decreasing only $i$ and $t$ by $1$.
If instead $t = g'$, then $t = g' \le g < p \le i$ by~\eqref{eq:cap1} (as $a, c > 0$), so $I \setminus J$ is nonempty.
Choose a color in $I \setminus J$, decreasing only $i$ and $u$ by $1$.
Applying~\eqref{eq:cap2} to $(a-1, b, c)$ with $\min(a-1, c) \le a-1$, and using $j \ge q'$ and $t = g'$, yields
\[
  h' \le a - 1 + s + q' - g' \le i - 1 + j - t = u - 1.
\]
The right singleton $z$ is handled symmetrically.

\paragraph{Center singleton $y$ ($c \ge 1$).}
Use a free center color outside $I \cup J$ if one exists.
Otherwise $u = c + s$, so any center color gives $u - 1 = c - 1 + s \ge h'$.
If $i \le p'$ and $j \le q'$, then $t \ge g'$ and~\eqref{eq:cap3} give
\[
  c + s = i + j - t \le p' + q' - g' \le h' + s \le c - 1 + s,
\]
a contradiction.
Thus at least one side has slack, meaning $i > p'$ or $j > q'$.
Use a color exclusive to a side with slack if one exists; only that side's count ($i$ or $j$) and $u$ decrease by $1$.
If the left side has slack ($i > p'$) but $i = t$, then $j = u = c + s > q'$ by~\eqref{eq:cap1}, so the right side also has slack; the reflected case is identical.
Hence, when neither slack side has an exclusive color, both sides have slack and $i = j = t = c + s$.
Choosing a shared color then preserves $i - 1 \ge p'$, $j - 1 \ge q'$, and $u - 1 \ge h'$, while $g' \le p' \le c - 1 + s = t - 1$ by~\eqref{eq:cap1}.

\paragraph{Left joint token $A$ ($a, c \ge 1$).}
Both $a$ and $c$ decrease by $1$, so $h' = h - 1$.
Since $\min(a, c)$ drops by $1$ and $\min(2a, h)$ drops by at least $1$, we have $p' \le p - 1$.
If $i > t$, choose a color in $I \setminus J$; then $i - 1 \ge p - 1 \ge p'$ and $u - 1 \ge h - 1 = h'$, while $j$ and $t$ are unchanged.
Otherwise $i = t$ and $j = u$.
By~\eqref{eq:cap1}, $t = i \ge p > g \ge g'$ because $\min(a,c) > 0$, so a shared color exists.
Choosing one decreases all four counts by $1$, preserving $i - 1 \ge p'$, $u - 1 \ge h'$, and $t - 1 \ge g'$, while $j - 1 = u - 1 \ge h' \ge q'$ by~\eqref{eq:cap1}.
The right joint token $B'$ is handled symmetrically.

\begin{proof}[Proof of Theorem~\ref{thm:win}]
Necessity was proved in Section~\ref{sec:necessary}.
For sufficiency, induct on $a + b + c$.
When $a + b + c = 0$, no legal request remains.
Otherwise, every legal request strictly decreases $a + b + c$ and admits a reply preserving~\eqref{eq:win} by the case analysis above.
Selecting such a reply deterministically (breaking ties in a fixed order) and applying the induction hypothesis yields a single online strategy covering all legal continuations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
For $w = 1$, no two conflicting tokens can be presented, so one color suffices.
For $w \ge 2$, set $s = \lceil \lfloor w/2 \rfloor / 3 \rceil$.
Then $s \ge 1$ and $\lfloor w/2 \rfloor \le 3s$, so $w \le 6s + 1$.
At the empty initial position, $a = b = c = w$ and $i = j = u = t = w + s$; since $p = q = h = w$ and $g \le w$, all four inequalities in~\eqref{eq:win} hold.
Theorem~\ref{thm:win} therefore provides a winning strategy matching the lower bound of Section~\ref{sec:lower}.
Finally, writing $w = 6r + \ell$ with $0 \le \ell \le 5$ gives $s = r$ for $\ell \in \{0,1\}$ and $s = r + 1$ for $\ell \in \{2,3,4,5\}$, which equals $\lfloor (w+4)/6 \rfloor$.
\end{proof}

\subsection*{Sharpness of the width range}

For each fixed integer $s \ge 1$, the condition $1 \le w \le 6s + 1$ is sharp for the equivalence in Theorem~\ref{thm:win}.
At any width $w \ge 6s + 2$, the empty initial position still satisfies~\eqref{eq:win} (since $p = q = h = w$ and $g \le w$), yet a winning strategy would require $3s \ge \lfloor w/2 \rfloor \ge 3s + 1$ by Section~\ref{sec:lower}.
In particular, at $w = 8$ with $9$ colors ($s = 1$), the empty position passes all four tests yet is losing.

\section{Implementation and an equivalent edge-coloring game}\label{sec:impl}

\paragraph{Choosing a color in $O(1)$ time.}
Given an incoming request, the spare count $s$ and the six counts $(a,b,c,i,j,t)$ determine an admissible color category by the rules of Section~\ref{sec:strategy}.
To output an actual color, maintain the palette in eight doubly linked lists indexed by the subsets of $\{L,C,R\}$ at which each color remains free.
For example, coloring a center request with a left-exclusive color removes a color from the list for $\{L,C\}$ and inserts it into the list for $\{L\}$, while a left singleton outside $I$ may draw from either the $\{L\}$ or the $\{L,R\}$ list.
In every case, inspecting the one or two lists corresponding to the chosen category, taking the first color from any nonempty list, and moving it to the list for its updated free set takes $O(1)$ time per request on a word RAM (after $O(w+s)$ initialization), using $O(w+s)$ words of memory.

\begin{example}[Two legal replies to the same request]
Take $w = 8$ and $s = 2$.
After four $x$-tokens and four $z$-tokens, suppose $X = \{1,\ldots,6\}$, $Z = \{5,\ldots,10\}$, and $Y = \{1,\ldots,10\}$, so $(i,j,u,t) = (6,6,10,2)$ and the position is winning.
When a center singleton $y$ arrives, no center color lies outside $I \cup J$, and the updated thresholds are $(p',q',h',g') = (4,4,7,2)$.
Choosing the left-exclusive color $1 \in I \setminus J$ leads to $(5,6,9,2)$, which remains winning.
Choosing the shared color $5 \in I \cap J$ instead is locally legal but yields $(5,5,9,1)$, forfeiting the winning guarantee because $t' = 1 < g'$.
\end{example}

\paragraph{An equivalent online edge-coloring game.}
Attach one private leaf to each vertex of the path $L\text{--}C\text{--}R$, forming a five-edge tree.
Identify the two path edges with $A$ and $B'$, and the three leaf edges with the singleton types $x, y, z$.
Repeated tokens correspond to parallel edges, token conflict is exactly edge incidence, and since each leaf has degree at most that of its neighbor, the width-$w$ promise is equivalent to a maximum-degree bound of $w$.
Because this correspondence preserves both arrival order and available colors at every step, Theorem~\ref{thm:exact} also determines the optimal palette size for irrevocable online edge coloring of multigraphs supported on this known five-edge tree under a known maximum-degree bound $w$.

\section{Related work}

In the token coloring framework of Milans and Wigal~\cite[pp.~154--155]{MW20}, the unrestricted game $f$ studied here allows repeated tokens at each vertex, whereas the restricted variant $f^*$ permits at most one token per vertex.
Among the minimal graphs that are not token-perfect, Milans and Wigal determined the asymptotic value of $f(w,G)$ for odd cycles and for the gem $P_5^2$, leaving open only the bull graph and the house $C_5^+$~\cite[pp.~157, 160--161, 164]{MW20}.
Methodologically, their proof for the gem~\cite[Theorem~10, pp.~163--164]{MW20} already groups colors by the sets of vertices on which they appear in order to track invariants of a specific strategy; Theorem~\ref{thm:win} extends this viewpoint on the bull graph by using free-color overlaps to characterize winning status for \emph{arbitrary} proper partial colorings throughout the optimal-palette range.

The question of deciding winning partial colorings also connects to earlier work on precolored online coloring games.
Kudahl~\cite[Section~2, arXiv version]{Kudahl15} distinguishes deciding the winner from an empty graph from deciding the winner starting from a given precoloring, proving PSPACE-completeness when the final graph is known in advance but vertices are revealed sequentially without their identities.
In our model, by contrast, the host graph is fixed and each request names a host vertex whose final multiplicity remains unknown, permitting a closed-form criterion in four inequalities.
For online coloring with a proper interval representation, Curbelo and Malko~\cite[Propositions~2.1 and~2.2]{CM25} use color permutations and reflection to transfer adversarial winning strategies between symmetric game states for lower-bound constructions, rather than characterizing all winning positions for the coloring algorithm.

From the perspective of incremental multicoloring and frequency allocation, our game specifies a known upper bound $w$ on the final offline chromatic number without requiring that bound to be attained.
For bipartite graphs, Chrobak, Je\.{z}, and Sgall~\cite[Lemma~3.1, arXiv version]{CJS13} characterize asymptotic competitive ratios via families of frequency sets, while Christ, Favrholdt, and Larsen~\cite[Theorem~4, arXiv version]{CFL15} study online multicoloring with advice in which the algorithm receives the exact offline optimum rather than merely an upper bound.
Finally, under the five-edge tree reformulation of Section~\ref{sec:impl}, our results complement recent studies of online multigraph edge coloring: whereas Ghosh and Stoeckl~\cite[Theorem~3]{GS24} analyze memory and palette tradeoffs for arbitrary multigraphs arriving edge by edge, fixing the five-edge support tree allows us to determine the exact integer palette size for every degree bound $w$.

\section*{Computational cross-checks and archive}

Although all results in this paper rest solely on the elementary proofs given above, we cross-checked the finite-state behavior and arithmetic lemmas computationally.
An independent recursive five-vertex game solver (operating without reference to the thresholds~\eqref{eq:win}) agreed with Theorem~\ref{thm:win} on all $58{,}977{,}232$ color-permutation-reduced reachable states across the $22$ in-scope pairs $(w,s)$ tested for $1 \le w \le 15$, while confirming losing states satisfying~\eqref{eq:win} outside the range $w \le 6s + 1$.
Two SMT solvers (cvc5 and Z3) independently verified the same $39$ encoded integer obligations underlying Lemma~\ref{lem:cap} and Section~\ref{sec:strategy}.
In addition, exhaustive enumeration over $1 \le w \le 4$ and $0 \le s \le 2$ ($2{,}878$ reachable states and $96{,}643$ state--demand pairs) verified Proposition~\ref{prop:offline} together with all $500$ offline completions in the Section~\ref{sec:state} example.
These finite tests provide independent corroboration only and do not constitute formal proof verification.
The original standalone paper and verification artifacts are archived in the Limitator v1.0.0 release (\href{https://doi.org/10.5281/zenodo.25733642}{Zenodo, doi:10.5281/zenodo.25733642}; \href{https://github.com/AquaticCC/limitator/tree/v1.0.0/experiments/composition/bull_review_20261228}{verification directory}).

\section*{Author contributions and use of AI}

Yingtao Chen is the sole author of this paper and takes full responsibility for its contents.
He initiated the broader study of composable local resource-allocation rules from which this problem arose, set the research objectives, directed the search for counterexamples, literature checks, and independent proof reviews, and decided to develop the result as a standalone paper.

Two AI systems assisted substantially with the mathematical development, verification, and exposition.
OpenAI's GPT-6.3 Astra formulated the resource-allocation problem as online token coloring on the bull graph, derived the matching bounds, the online strategy, the winning-state criterion (Theorem~\ref{thm:win}), and the offline completion criterion (Proposition~\ref{prop:offline}), drafted the proofs and initial exposition, identified and repaired a boundary gap at $c = 0$, assisted with the literature search, and implemented the finite-state solver and SMT/enumeration checks.
Google's Gemini Neon prepared the initial standalone LaTeX manuscript and static source checks, conducted an independent review of the proof exposition and citations, and performed the final prose, structural, and LaTeX editorial polish of this version.

Neither AI-assisted checking nor finite computational testing substitutes for formal proof verification or external human peer review.

\end{document}